\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={The Weyl curvature hypothesis from a wall: the first leaves of the universe have no shape to have},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The Weyl curvature hypothesis from a wall: the first leaves of
the universe have no shape to have}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026; revised December 2026}

\begin{document}
\maketitle
\begin{abstract}
Penrose proposed that the initial singularity has zero Weyl curvature,
and that this low gravitational entropy is the origin of the second law.
We show that in a flat four-space base the condition is not imposed but
forced. In the base the universe's matter occupies one advancing round
three-sphere (the leaf, whose history is the stack), with one
ultraviolet wall on each harmonic's slope,
\(\lambda_\ell = \ell(\ell + 2) \le (\Lambda a)^2\). A leaf's shape is
its normal displacement, one number per point, so its shape modes are
the scalar harmonics. Below \(\Lambda a = \sqrt8\) no mode with
\(\ell \ge 2\) fits under the wall, and below \(\sqrt3\) only the
monopole does. Neither is shape. Written on the support function,
\(h = a + b\cdot n\) is exactly a sphere of radius \(a\) centred at
\(b\): \(\ell = 0\) is the dilation of \(E^4\), the advance itself, and
\(\ell = 1\) is a translation, at every amplitude. The leaf's earliest
positions are exactly round because nothing else fits. The round history
reconstructs to closed Friedmann--Robertson--Walker, whose Weyl tensor
vanishes for every scale factor. So the gravitational configuration
space starts at dimension zero, while matter can be thermal: Penrose's
split, with gravity at its minimum and matter near its maximum. The
first shape mode, \(\ell = 2\), is born at \(\Lambda a = \sqrt8\), a
radius of \(0.65\) Planck lengths. After that the count of shape modes
grows as \((\Lambda a)^3/3\), and with it the room for Weyl curvature.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322841}{10.5281/zenodo.24322841},
with its verification script (test 616) and run log. Appendix V indexes
every displayed result against the check that verifies it and discloses
the use of AI systems. The author's other work is archived at concept
DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} The second law needs a low-entropy past, the
Past Hypothesis (Albert 2000). Penrose located it in gravity: the
initial state had vanishing Weyl curvature, while the matter was near
thermal equilibrium (Penrose 1979). Measures of gravitational entropy
built on the Weyl tensor have since been proposed (for example Clifton,
Ellis and Tavakol 2013). Isotropic initial singularities give the
hypothesis a precise form (Goode and Wainwright 1985). Closed FRW is
conformally flat for any scale factor.

\textbf{What is new.} In the base the hypothesis is a counting
statement. A physical cutoff on the leaf's own modes leaves the leaf's
earliest positions with no shape degree of freedom, so their Weyl
curvature is zero because no other state exists, not because one was
chosen. The same wall fixes Newton's constant {[}W1{]}, so the
low-entropy start and the strength of gravity come from one number.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{five-modes-no-shape}{%
\subsection{2. Five modes, no shape}\label{five-modes-no-shape}}

\textbf{Proposition 2.1.} \emph{Shape modes of a round leaf of radius
\(a\) are scalar harmonics of degree \(\ell\), multiplicity
\((\ell + 1)^2\), each admitted when
\(\lambda_\ell = \ell(\ell + 2) \le (\Lambda a)^2\).} \emph{(a) Below
\(\Lambda a = \sqrt3\) only \(\ell = 0\) is admitted. From \(\sqrt3\)
the four \(\ell = 1\) modes join it, five in all, and no mode with
\(\ell \ge 2\) is admitted below \(\sqrt8\).} \emph{(b) None of these is
shape. Write the leaf, convex near round, by its support function
\(h(n)\), \(n \in S^3\). A sphere of radius \(a\) centred at \(b\) has
\(h(n) = a + b\cdot n\) exactly, at every amplitude: \(\ell = 0\) is the
radius, moved by the dilation of \(E^4\), and \(\ell = 1\) is a
translation. So a support function with no \(\ell \ge 2\) part is
exactly a round sphere: on the unit \(S^3\) every first harmonic
satisfies \(\nabla^2(b\cdot n) + (b\cdot n)\gamma = 0\) (Obata), so the
principal-radius operator of \(h = a + b\cdot n\) is
\(\nabla^2h + h\gamma = a\gamma\), at every \(b\) (\(|b| < a\) only
keeps the origin inside, \(h > 0\)). At first order the normal
displacement is \(h - a\), so these are the harmonics the wall counts.
The six rotations are tangent to the sphere.} \emph{(c) The number of
shape modes under the wall is \(\sum_{n=3}^Nn^2 = N(N+1)(2N+1)/6 - 5\)
with \(N = \lfloor\sqrt{1 + (\Lambda a)^2}\rfloor\), and zero for
\(N < 3\): \(0, 0, 9, 25, 50, 86\) at \(N = 1, \ldots, 6\). It grows as
\((\Lambda a)^3/3\), with ratio \(1.005\) at \(\Lambda a = 300\).}
\emph{(d) The first shape mode, \(\ell = 2\), is born at
\(\Lambda a = \sqrt8\), that is at \(a = \sqrt{8/6\pi} = 0.651\) Planck
lengths.} \emph{(test 616 P1, P2, P3, P5, P6)}

The support function is the right variable for the count. Written as a
radial graph over a fixed centre, the same translated sphere is
\(r(w) = b\cdot w + \sqrt{a^2 - |b|^2 + (b\cdot w)^2}\), which picks up
an \(\ell = 2\) part at order \(|b|^2/a\) (P6), although nothing about
its shape has changed. So the leaf's earliest positions carry no lift
and no corrugation, and are exactly round. Their only modes are the
advance itself and the rigid translations of the sphere in \(E^4\),
which are gauge. No tensor modes are added below \(\sqrt8\) either.
Transverse-traceless deformations of the round metric are barred at
first order by realizability in \(E^4\) ({[}MA{]}, Theorem E), and the
coarse-grained tensor part of the metric is a composite of the normal
displacement, which reaches tensor level \(L\) only from scalar degrees
\(\ell_1 + \ell_2 \ge L + 2\) ({[}W5{]}, Proposition 5.1); rigid
translations, \(h = a + b\cdot n\), induce an exactly round metric at
every \(b\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{zero-weyl-curvature-forced}{%
\subsection{3. Zero Weyl curvature,
forced}\label{zero-weyl-curvature-forced}}

\textbf{Proposition 3.1.} \emph{The round history reconstructs to closed
FRW, \(ds^2 = -dt^2 + a(t)^2(d\chi^2 + \sin^2\chi\,d\Omega^2)\), and its
Weyl tensor vanishes identically for every \(a(t)\).} \emph{(P4,
symbolic)}

So below \(\Lambda a = \sqrt8\), \(C_{abcd} = 0\) is not an initial
condition someone chose. There is no other state to start in. The
gravitational entropy starts at zero because the gravitational
configuration space starts at dimension zero: the shape sector has one
state, its vacuum, so its entropy is zero in any state of the whole.
Matter is a separate sector, cut by the same wall level by level, and it
can be thermal in the modes it has. That is Penrose's split exactly.

From \(\Lambda a = \sqrt8\) the shape modes are born one level at a
time, and the gravitational configuration space grows as
\((\Lambda a)^3/3\). The leaf's total mean curvature grows, which is the
monotone second law of {[}G1{]}. Lumps form, throats open, and the Weyl
curvature grows with them. The directional arrow comes from the
positivity of the generator along the advance {[}W4{]}. The
thermodynamic arrow's low start comes from the wall.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{scope}{%
\subsection{4. Scope}\label{scope}}

\begin{itemize}
\tightlist
\item
  The statement concerns the gravitational, shape sector. Matter is
  separate and is not forced to be in any particular state.
\item
  How the first lumps grow after \(\Lambda a = \sqrt8\), and a bounce
  leaf, which would need a volume term and would keep its \(\ell \ge 2\)
  modes, are outside this paper.
\item
  The scalar spectrum observed in the CMB needs an inflaton, taken over
  from standard physics {[}W5{]}. The point here is only the initial
  Weyl curvature.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{5. Summary}\label{summary}}

With one wall on the leaf's own modes, the leaf's earliest positions
have at most five admitted modes, the advance and the four translations
of \(E^4\), and none of them is shape. So they are round, the
reconstructed universe is closed FRW, and its Weyl tensor is zero for
any expansion history. Penrose's Weyl curvature hypothesis becomes a
theorem about counting. The gravitational entropy starts at zero because
there is nothing yet for it to count, and the same wall fixes \(G\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Script.} \texttt{test\_616\_weyl\_from\_ceiling.py} (Python 3,
sympy, numpy), 6 checks, all pass. Its docstring registers each check
before the run. The run log is \texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
result & check \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 2.1 (a), (c) & P1, P5 \\
Proposition 2.1 (b) and the support function & P2, P6 \\
Proposition 2.1 (d) & P3 \\
Proposition 3.1 & P4 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification script. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by the script here or is a cited result.
All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  D. Z. Albert, \emph{Time and Chance}, Harvard University Press, 2000.
\item
  T. Clifton, G. F. R. Ellis and R. Tavakol, \emph{A gravitational
  entropy proposal}, Class. Quantum Grav. 30 (2013) 125009.
\item
  S. W. Goode and J. Wainwright, \emph{Isotropic singularities in
  cosmological models}, Class. Quantum Grav. 2 (1985) 99--115.
\item
  R. Penrose, \emph{Singularities and time-asymmetry}, in \emph{General
  Relativity: An Einstein Centenary Survey}, ed.~S. W. Hawking and W.
  Israel, Cambridge University Press, 1979, 581--638.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}G1{]} \emph{Thermodynamics of a convex hypersurface in flat
  four-space: Steiner's chain as a first law, and Smarr's relation as
  the Alexandrov--Fenchel equality}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322813}{10.5281/zenodo.24322813}.
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\item
  {[}W5{]} \emph{A closed universe with a tension: what a flat
  four-space base excludes in cosmology, and where the data stand in
  November 2026}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322835}{10.5281/zenodo.24322835}.
\item
  {[}MA{]} \emph{Riemannian three-manifolds as hypersurfaces of
  Euclidean four-space: the realizability operator, its symbol, and its
  linearisation at the round sphere}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}.
\end{itemize}

\end{document}